\documentclass[11pt,letterpaper]{article}
\usepackage[margin=.94in,top=.85in,bottom=.88in,headheight=14pt,headsep=17pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,xcolor,microtype,fancyhdr,tikz,enumitem}
\definecolor{ink}{RGB}{20,69,79}\definecolor{rust}{RGB}{160,75,32}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Mark Gladden},pdftitle={Identical strip laws and different Bose susceptibilities on the square lattice}]{hyperref}
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}\newtheorem{prop}[thm]{Proposition}
\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F_2}\newcommand{\E}{\mathbb E}\newcommand{\rd}{\,\mathrm d}
\newcommand{\cat}[1]{\smallskip\noindent\textbf{#1.}\enspace}
\setlist[enumerate]{leftmargin=*,topsep=4pt,itemsep=3pt}
\pdftrailerid{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Identical strip laws and different Bose\par susceptibilities on the square lattice\par}
\medskip
{\large Mark Gladden\par}
{\small EQP AI, independent research laboratory\par}
\end{center}
\begin{abstract}
Can complete spatial statistics in two perpendicular directions determine the response of an ideal Bose gas at saturation? For one fixed stationary binary potential on the square lattice, the answer is no at every prescribed strip width. We construct a second potential that agrees in law on every infinite horizontal strip and on every infinite vertical strip of that width, considered separately. Both potentials are mixing, have spectral bottom zero, and have finite saturation density. The density derivative at that edge is infinite in the reference and finite in the alternative; indeed the latter has every positive inverse density-of-states moment finite. A diagonal pair distinguishes the two laws. The minimum compatible edge susceptibility grows, up to constants, as $\log W/\log\log W$ with the strip diameter $W$. The proof links a hidden parity of two binary coordinate coefficients to a change in the frequency of low-energy states.
\end{abstract}
\section{What is measured}
Let $H_X=-\Delta+vX$ on $\ell^2(\Z^2)$, where $X_z\in\{0,1\}$, $v>0$, and
$(-\Delta f)(z)=\sum_{|y-z|_1=1}(f(z)-f(y))$. Its kinetic form counts each undirected bond once. Write $\nu_X(S)=\E\langle\delta_0,\mathbf1_S(H_X)\delta_0\rangle$ for the normalized density-of-states (DOS) measure of a stationary field, $N_X(E)=\nu_X([0,E])$ and $M_a(X)=\int E^{-a}\rd\nu_X(E)$ for $a>0$. For fixed inverse temperature $\beta>0$, let
\begin{align}
 \rho_X(-h)&=\int\frac{\rd\nu_X(E)}{e^{\beta(E+h)}-1},&
 \chi_X(h)&=\int \frac{\beta e^{\beta(E+h)}}{(e^{\beta(E+h)}-1)^2}\rd\nu_X(E).\label{bose}
\end{align}
For $h>0$, $\chi_X(h)$ is the derivative with respect to chemical potential $\mu$, at $\mu=-h$ (not the derivative with respect to $h$). The edge quantities at $h=0$ are normal-side limits. All spectra lie in $[0,8+v]$; thus $\rho_X(0)<\infty$ iff $M_1<\infty$, and $\chi_X(0)<\infty$ iff $M_2<\infty$. No spectral density function is assumed.

Fix an integer $W\ge1$. A horizontal strip is $\Z\times\{b,\ldots,b+W\}$; a vertical strip is its transpose. There are $W+1$ sites across the short direction. The observation specifies the \emph{population law} of the restriction to each such set. It gives neither a coupling of different strip readings nor the law on their union. Equality on a strip is equivalent to equality on its finite subsets by uniqueness on cylinder events.
\begin{thm}[Separate-strip nonidentification]\label{main}
There is a single stationary binary field $A$ and for every $W\ge1$ a stationary binary field $B_W$ with identical separate strip laws at diameter $W$. Both are factors of independent identically distributed site inputs, hence mixing. Both have lower spectral edge zero and finite saturation density; $\chi_A(0)=\infty$ but $M_a(B_W)<\infty$ for every $a>0$. The two fields have different two-site laws at displacement $(2L,2L)$, where $L$ is the smallest power of two at least $W$.
\end{thm}
\section{The reference and its modification}
Let $D_j=2^{2^j}$ and $w_j=j^{-1/2}-(j+1)^{-1/2}$, $j\ge1$. Fix $0<c\le1/8$. At each lattice vertex and independently at every level $j$, propose the square of $D_j$ sites per side with that vertex as lower corner, with probability $cw_j/D_j^2$. Accept it if \emph{no other proposal} of equal or larger side intersects it, whether or not that other proposal is accepted. The accepted squares, called hosts, are disjoint. Conditional on a proposal at level $j$, the mean number of blockers is at most
\[
 \sum_{k\ge j}(D_j+D_k-1)^2\,cw_k/D_k^2\le 4c/\sqrt j\le1/2.
\]
Thus its acceptance probability $a_j$ is between $1/2$ and $1$. Exactly $D_j^2$ anchors at level $j$ cover the origin, so its probability of having an owner of that level is $cw_ja_j$.

For a host of side $D=2^m$, write the relative site coordinates $x,y\in[0,D-1]$ as length-$m$ binary vectors, least significant digit first. Draw independent uniform slopes $s,t\in\F^m$ and offset $d\in\F$. Its pre-edit trap bit is
\begin{equation}
 Z(x,y)=d+\langle s,x\rangle+\langle t,y\rangle\pmod 2.\label{word}
\end{equation}
Independently choose one mark index $i$ with probabilities $w_i$ and put $\epsilon=D_i^{-4}$. At each host site independently given the mark, refresh its bit with probability $\epsilon$ to an independent fair bit. Uncovered sites have independent fair bits. All decorations on different owners are independent conditional on the geometry and marks. This defines $A$. In particular, its distinct sites have unbiased pairwise independent bits even conditional on the geometry and marks: the common fair offset hides the first bit, and the difference of two words within a host is a nonzero linear form of the fair slopes.

\cat{Changing only one joint law} Set $L=2^{\lceil\log_2 W\rceil}$. In hosts with $D<4L$ leave the law alone. In each eligible host $D\ge4L$, label coefficients by their digit \emph{significance} $1,2,4,\dots,D/2$. Draw the low coefficients, those below $L$, as before. Unless \emph{both} low blocks are zero, draw all remaining bits as before. On the both-zero event (probability $L^{-2}$) instead draw the higher slopes uniformly subject to the single constraint
\begin{equation}
 s_{2L}+t_{2L}=1\quad\text{in }\F.\label{gate}
\end{equation}
Keep the offset free in all cases and apply the same mark and site refresh mechanism to the resulting bits. This defines $B_W$, including $L=1$, when the low blocks are empty. Both fields are measurable translation-equivariant functions of iid site stacks of proposals and decorations: the acceptance test is a countable intersection and each site has at most one accepted owner. Mixing follows by approximating any two events in the input by finite-coordinate events, whose distant translates are independent. In particular each axial shift is ergodic. This is mixing for fixed events, not a quantitative mixing bound.

\section{What the strip masks and a diagonal detects}
In an eligible host intersected by a vertical strip write $x=qL+r$, $0\le r<L$. At most two consecutive indices $q,q+1$ appear. Condition on the low slopes, all $y$ slopes, and every remaining high $x$ slope other than $a=s_L$, but \emph{not} on $a,d$. The conditioning data need not have the same joint distribution in both fields: on the gate they contain the constrained pair. What matters is that the low blocks and the $y$ slopes alone have their original law. Given the enlarged data, the two independent fair bits $a,d$ remain free. Up to the fixed $r,y$ contributions the two observed coarse signs (as bits) are
\[
 (d+(q\bmod2)a+u,\quad d+((q+1)\bmod2)a+u').
\]
Here $u,u'$ are arbitrary biases from the conditioned high coefficients. As $q$ advances, its least digit always flips, including at a carry. Thus the two outputs run bijectively through $\F^2$, irrespective of the biases. For one index just take one marginal. After integrating over the other high $x$ bits, the entire strip piece is therefore a deterministic decoding of the unchanged low blocks and $y$ word with one or two independent fair offsets. The same reasoning with $x,y$ exchanged covers every horizontal strip. Conditional on marked geometry, take the product over owners for a finite set of pixels, apply the common product refresh channel and integrate. Cylinder uniqueness now gives the full infinite-strip assertions.

\begin{center}
\begin{tikzpicture}[x=.52cm,y=.52cm,inner sep=1pt,font=\small]
\begin{scope}
\fill[ink!15] (1,0) rectangle (3,4);
\draw[black!35,step=1] (0,0) grid (4,4);\draw[ink] (1,0) rectangle (3,4);
\node[below] at (2,-.18){Vertical strip};
\end{scope}
\begin{scope}[xshift=3.3cm]
\fill[ink!15] (0,1) rectangle (4,3);
\draw[black!35,step=1] (0,0) grid (4,4);\draw[ink] (0,1) rectangle (4,3);
\node[below] at (2,-.18){Horizontal strip};
\end{scope}
\begin{scope}[xshift=6.6cm]
\draw[black!35,step=1] (0,0) grid (4,4);
\draw[dashed,rust] (.5,.5)--(2.5,2.5);
\fill[rust] (.5,.5) circle (.13) (2.5,2.5) circle (.13);
\node[below] at (2,-.18){Diagonal pair};
\end{scope}
\end{tikzpicture}
\end{center}
\noindent\small\textbf{Figure 1.} The smallest eligible host ($D=4$, $W=L=1$). Each shaded two-line marginal agrees separately; the two marked sites belong to neither kind of common strip. The panels are different observations, not a joint reading.\normalsize

\cat{A diagonal test} Let $\delta_x=x\mathbin{\mathrm{xor}}x'$ and similarly $\delta_y$ for a distinct pair in one eligible host. For signs $(-1)^Z$ their product is a character of the two slopes. Under $A$ its mean is zero. Conditional on the gate, the high-slope distribution changes from uniform to uniform on the odd hyperplane \eqref{gate}. By character orthogonality only its defining nontrivial character changes mean, from $0$ to $-1$; the low coefficients are zero. Off the gate there is no change. Consequently the pre-edit sign correlation, conditional on geometry and marks, is
\begin{equation}
 -L^{-2}\,\mathbf1\{\lfloor\delta_x/L\rfloor=\lfloor\delta_y/L\rfloor=2\}.
 \label{diag}
\end{equation}
One-site means are zero, so the two-bit total variation distance at the host origin and $(2L,2L)$ is $1/(2L^2)$ \emph{before editing and conditional on that eligible host}, averaged over its gate. Independent refresh at distinct sites multiplies the sign correlation by $(1-\epsilon)^2$. For the stationary pair at this displacement all contributions are nonpositive: different owners give zero, as do original small hosts. With positive probability the first site is the origin of an accepted eligible host, making the contribution strictly negative. The global distance is strictly positive, not in general the displayed conditional value. A cross can see the pair by placing one site on each arm.

\cat{The spectral consequence of the same parity} Every host-aligned $4L$-square in an eligible host of $B_W$ contains exactly half ones before editing. If a low slope is nonzero, its digit pairs sites of opposite value. If both vanish, \eqref{gate} guarantees a nonzero coefficient of significance $2L$. Its digit also varies freely on that square. The balanced squares rule out arbitrarily large empty pre-edit squares within an eligible host; they do not give a deterministic gap after refreshes.
\section{Clean squares force low-energy mass}
For a stationary field $X$ let $p_\ell(X)$ be the probability that $\{0,\ldots,\ell-1\}^2$ is free of traps. The following estimate uses only this probability, not a common host structure for different fields.
\begin{lem}[One scale at a time]\label{trials}
For every integer $\ell\ge4$ and stationary $X$, $N_X(C_0/\ell^2)\ge p_\ell(X)/\ell^2$, with $C_0=64$. Consequently, for any finite set $\mathcal D$ of dyadic $\ell\ge4$ satisfying $h\ell^2\le1$,
\begin{equation}
 I_X(h):=\int(E+h)^{-2}\rd\nu_X(E)\ \ge\ c_0\sum_{\ell\in\mathcal D}\ell^2p_\ell(X).\label{layerlb}
\end{equation}
\end{lem}
\begin{proof}
Tile a large square by $\ell$-squares. For each clean tile take the product Dirichlet sine ground state on the inner $(\ell-2)$-square, zero on the rim and outside. Its Rayleigh quotient is $4(1-\cos(\pi/(\ell-1)))\le C_0/\ell^2$. At this one scale the trial functions are orthogonal and there are no cross bonds between their supports. Min--max on their span and stationarity give the stated normalized expected eigenvalue count in finite volume. Expected empirical spectral measures of growing boxes converge weakly to $\nu_X$: finite-range polynomial diagonals agree away from a boundary of thickness at most the degree; approximate continuous functions by polynomials on the bounded spectral band. Either Dirichlet or free outer boundaries give the same limit. The closed interval estimate passes by the upper bound on the limsup of the closed-set mass. These steps do not require ergodicity of $X$.

Tonelli gives $I_X(h)=2\int_0^\infty N_X(E)(E+h)^{-3}\rd E$, also at $h=0$ by monotone convergence in the extended sense. For each $\ell$ integrate on $[C_0/\ell^2,2C_0/\ell^2]$; the intervals are disjoint and the integral there is at least a constant times $\ell^2p_\ell(X)$. We sum energy integrals, not eigenvector counts at different scales.
\end{proof}
\begin{lem}[Reference clean probability]\label{refclean}
For dyadic $\ell\ge4$, put $J(\ell)=\min\{j\ge1:D_j\ge2\ell\}$. Then $\ell^2p_\ell(A)\ge c/(256J(\ell))$, and $J(\ell)\asymp1+\log(1+\log\ell)$.
\end{lem}
\begin{proof}
In a level-$j$ host, $j\ge J(\ell)$, tile by aligned $2\ell$-squares. Exactly one quarter of host offsets lie in the first $\ell$ coordinates of such a tile on each axis, so an $\ell$-patch starting at any such offset fits. Given all higher coefficients, the $2\log_2(2\ell)$ free low coefficients and adjusted offset make the entire tile zero with probability $1/(8\ell^2)$. Indeed they must all vanish. If its mark $i\ge J(\ell)$, the tested $\ell$-patch suffers no refresh with probability $(1-\epsilon)^{\ell^2}\ge1-\ell^2\epsilon\ge1/4$. Sum over possible host anchors for a fixed start; accepted ownership events are disjoint. Each has acceptance probability at least half given proposal, independently of decoration, and each index tail $\sum_{j\ge J}w_j=J^{-1/2}$. Multiplying these factors gives the bound.
\end{proof}
In particular $N_A(E)\gtrsim E^2/[1+\log(1+\log(1/E))]$ at all sufficiently small $E>0$: take the smallest dyadic $\ell$ with $C_0/\ell^2\le E$ in the two lemmas. Equation \eqref{layerlb} already gives $I_A(0)=\infty$. We next show why the same conclusion does not hold for the strip-matched field.

\section{Bounding the states that survive the edits}
We use volumes $V=n^2$ with dyadic $n$ chosen in $(a_0/(2\sqrt{2E}),a_0/\sqrt{2E}]$, $a_0>0$ a small fixed constant. Thus $V\asymp E^{-1}$. An \emph{environment} specifies all accepted geometry and its marks, but none of the slopes, offsets or site randomness. For each $V$ define the following exceptional-site rules. In $A$ a site is exceptional when it has a host with $D^2\ge V^{1/8}$ and $\epsilon\le V^{-1/8}$. In $B_W$ require both conditions and also
\begin{equation}
 D<4L\quad\text{or}\quad L>V^{1/16}.\label{cond}
\end{equation}
Write $S_X(V)$ for the probability that the origin is exceptional. All these labels are fixed by the environment.
\begin{prop}[A normalized low-state estimate]\label{nbd}
For $X=A$ or $B_W$, at sufficiently small $E$, with constants independent of $W$,
\begin{align}
 N_X(E)&\le C V^{-2}S_X(V)+ C\exp(-c_1 V^{1/16}),\label{key}\\
 N_X(E)&\le C E^2.\label{plain}
\end{align}
\end{prop}
\begin{proof}
\emph{A free box and the exceptional environments.}
In an $n$-square with Neumann (free graph) boundary the first nonconstant eigenvalue of the free Laplacian is $4\sin^2(\pi/(2n))\ge4/n^2$, by the path-graph cosine basis and separation of variables. By positivity of the potential at most one eigenvalue is at most $2E$. For a normalized such state $\psi$, the distance to its constant projection is at most $n\sqrt{2E}/2\le a_0/2$. On any set of site fraction $f$, its restricted norm is at least $\sqrt{f}\sqrt{1-a_0^2/4}-a_0/2$. For $f\ge1/4$ this is bounded below when $a_0$ is small. Thus a low state is impossible if at least $V/4$ sites are traps, since the resulting potential energy alone exceeds $2E$ for small $E$.

Conditional on any environment the trap count has mean $V/2$ and variance at most $V/4$: diagonal variances are $1/4$, and distinct-site covariances are zero for $A$ and nonpositive for $B_W$ by \eqref{diag}. By Chebyshev the conditional chance of a low state is at most $4/V$. Markov gives probability at most $4S_X(V)$ that more than $V/4$ sites are exceptional. The joint contribution to the low-state probability is therefore at most $16 S_X(V)/V$, without an independence assumption. In particular this step conditions on the hidden environment, \emph{not} on an observed trap count.

\emph{Traps in cells on the remaining environments.}
Tile the box by cells of dyadic side $r=2^{\lfloor(\log_2 n)/2\rfloor}\asymp V^{1/4}$. At least half the cells have at least $r^2/2$ nonexceptional sites. Call these cells good. Within a good cell at least $r^2/6$ sites belong to one of the following classes. Conditional on the environment, we bound the chance that the cell has no trap.
\begin{enumerate}
\item Exterior sites or small hosts ($D^2<V^{1/8}$). Choose one representative per owner, counting exterior sites as singletons. There are at least $r^2/(6V^{1/8})$ independent fair representatives, giving failure probability at most $\exp(-c_2 V^{3/8})$.
\item Noisy hosts ($\epsilon>V^{-1/8}$). At every designated site the event of a refresh to a trap is independent of all the others given the environment and has probability at least $V^{-1/8}/2$. The failure probability is again at most $\exp(-c_2 V^{3/8})$.
\item For $B_W$ only: eligible hosts ($D\ge4L$) with $L\le V^{1/16}$. If at least $V^{1/16}$ owners contribute, independent fair representatives suffice. Otherwise one owner contributes at least $r^2/(6V^{1/16})$ sites. Its intersection with the cell is a rectangle; each side is at most $r$ and therefore both sides are at least $r/(6V^{1/16})$. For sufficiently large $V$ this is at least $16L$, uniformly under the class condition. Discarding at most two incomplete host-aligned $4L$ intervals on each axis leaves at least a quarter of the rectangular area in complete squares. At least an eighth of the intersection consists of pre-edit traps by the balance property. Given the preword, these survive as traps independently with probability $1-\epsilon/2\ge1/2$. This gives failure probability at most $\exp(-c_2r^2/V^{1/16})$.
\end{enumerate}
The first two classes cover all nonexceptional sites in $A$, and all three do so in $B_W$. A union bound over good cells absorbs the number of cells into $C\exp(-c_3V^{1/16})$. No independence between cells or between scales is assumed.

\emph{Why one trap per good cell suffices.}
In each good cell $C$ with a trap choose one at $t_C$. Connect each of its $r^2$ sites to $t_C$ by an internal path of length at most $2r$. Cauchy--Schwarz and the crude multiplicity bound $r^2$ give
\[
 \sum_{x\in C}|\psi(x)|^2\le 2r^2|\psi(t_C)|^2+4r^3\!\sum_{e\subset C}|\nabla\psi(e)|^2.
\]
For a state at energy at most $2E$, summing over all good cells makes their total mass at most $(2r^2/v+4r^3)2E=o(1)$. Yet their union has fraction at least $1/2$, where the restricted norm has a fixed positive lower bound by the constant-projection estimate. Hence there is no low state when all good cells have a trap.

\emph{Normalization and limit.}
Drop bonds between the $n$-tiles of a large aligned box to lower its operator in the sense of forms. Its low-eigenvalue count is bounded by the sum of the free-boundary tile counts. Each tile contributes at most one, with the probabilities just bounded. Divide by $V$ per tile; this factor and the conditional Chebyshev factor are the two powers of $V^{-1}$ in \eqref{key}. For the closed target use
$N_X(E)\le \nu_X((-\infty,2E))\le\liminf_\Lambda\E\nu_{X,\Lambda}((-\infty,2E))$ for the normalized finite-volume measures, by the weak convergence above. The tile bound applies at $2E$. Applying $4/V$ on every environment gives \eqref{plain} independently of \eqref{key}.
\end{proof}

\cat{The two spectral edges} For fixed $L$, once $V$ is sufficiently large, no site can meet \eqref{cond} together with $D^2\ge V^{1/8}$. Thus \eqref{key} gives $N_{B_W}(E)\le C\exp(-c_4 E^{-1/16})$ eventually, below a possibly $W$-dependent energy. Tonelli's formula with exponent $a$ in place of $2$ proves finiteness of every $M_a(B_W)$. In both media every prescribed finite square is clean with positive probability: conditional on the finitely many owners meeting it and their positive marks, force all its covered sites to refresh to zero and all exterior bits in it to be zero. Ergodicity gives such a square somewhere almost surely for every integer side. The rimmed sine trials and nonnegativity then put the almost-sure spectral bottom at zero. Bound \eqref{plain} gives $M_1<\infty$ in both. This completes Theorem~\ref{main}.

In the reference, $S_A(V)\le C/[1+\log(1+\log V)]$: each of $D_j^2\ge V^{1/8}$ and $D_i^4\ge V^{1/8}$ requires its index to exceed $\log_2\log V-O(1)$, with independent mark weight and covered-site level mass at most $cw_j$. Each telescoping tail contributes an inverse square root of this index. Combining \eqref{key} with Lemmas~\ref{trials}--\ref{refclean} therefore sharpens the contrast to the all-small-energy estimate
\begin{equation}
 N_A(E)\asymp\frac{E^2}{1+\log(1+\log(1/E))}.\label{refupper}
\end{equation}
For example, at small $h>0$ this implies $\chi_A(h)\asymp \log(1/h)/[1+\log(1+\log(1/h))]$. Indeed the part below $h$ in the layer integral of Lemma~\ref{trials} costs $O(1)$ by \eqref{plain}; between $h$ and fixed small energy, \eqref{refupper} and $z=\log(1/E)$ give an integral of $[1+\log(1+z)]^{-1}$ up to $\log(1/h)$. Splitting at the square root of that upper limit gives the upper order, and its last half gives the lower. This concerns an integrated DOS, not its derivative or a universal amplitude.

\section{Minimum response under a strip-law constraint}
Fix $0<h_0<1$. For $0\le h\le h_0$ write $U=\log(1/h)$, with $U=\infty$ at $h=0$, and set
\[
 F(x)=1+\frac{x}{1+\log(1+x)}\qquad(x\ge0).
\]
Let $Q(W,h,\tau)$ be the infimum of $\chi_X(h)$ over stationary binary fields for which the marginal on every strip of either orientation is within total variation $\tau$ of that of $A$. Here total variation is the supremum of the absolute event-probability difference. Let $Q_{\rm reg}$ restrict this infimum to ergodic fields with all positive inverse moments finite. For arbitrary stationary competitors the target is the expected local DOS at the common energy origin; we need not assume that zero is their spectral edge.
\begin{thm}[Response price]\label{price}
Uniformly for $W\ge1$, $0\le h\le h_0$ and $0\le\tau\le1/4$,
\begin{equation}
 Q(W,h,\tau)\ \asymp\ Q_{\rm reg}(W,h,\tau)\ \asymp\
 F\bigl(\min\{\log(1+W),U\}\bigr).\label{cost}
\end{equation}
The constants may depend on $c,v,\beta,h_0$. In particular at the edge the exact-law price grows like $\log W/\log\log W$ up to factors independent of $W$; no extremizer or limiting amplitude is asserted.
\end{thm}
\begin{proof}
Throughout this range $\chi_X(h)\asymp I_X(h)$ because $s^2\beta e^{\beta s}/(e^{\beta s}-1)^2$ extends continuously to $1/\beta$ at zero and is bounded above and away from zero on $[0,8+v+h_0]$. The kernel also gives an absolute positive baseline for fixed parameters.

\emph{Lower bound from one orientation.}
Fix dyadic $4\le\ell\le W+1$. Count the fraction $Y_n$ of clean $\ell$-squares at the first $n$ consecutive origins along the long axis, with their other coordinate fixed to fit in one strip. It has mean $p_\ell(X)$ by stationarity. Under $A$, directional ergodicity gives $Y_n\to p_\ell(A)>0$ almost surely. For $0<\delta<1$ the event $Y_n>(1-\delta)p_\ell(A)$ therefore has limiting probability one in $A$. In a compatible $X$ its probability is at least the corresponding $A$ probability minus $\tau$. Nonnegativity, passage to the limit, then $\delta\downarrow0$ give $p_\ell(X)\ge(1-\tau)p_\ell(A)$. Ergodicity of $X$ was not used. This multiplicative estimate at fixed tolerance exploits unbounded strip length; a single finite patch would only give the additive comparison $p_\ell(X)\ge p_\ell(A)-\tau$.

Apply \eqref{layerlb} up to $\ell\le\min(W+1,h^{-1/2})$, dropping the rounding cap for $h=0$. There are $m+O(1)$ dyadic scales where $m=\lfloor\log_2\min(W+1,h^{-1/2})\rfloor$. For $\ell=2^k$, Lemma~\ref{refclean} contributes $\gtrsim1/[1+\log(1+k)]$ per scale as $1-\tau\ge3/4$. The last half of the scales give $\gtrsim m/[1+\log(1+m)]$ for large $m$. The positive baseline covers bounded $m$. Since $m$ differs by at most constants and fixed factors from $\min(\log(1+W),U)$, this gives the lower in \eqref{cost} for every feasible field.

\emph{Upper bound from $B_W$.}
This field is feasible even at $\tau=0$. In the integral for $I_{B_W}(h)$ energies above a fixed small threshold cost $O(1)$. For $h>0$, energies below $h$ also cost $O(1)$ by \eqref{plain} (increase its constant to cover bounded $E$). The stretched-exponential term in \eqref{key} is integrable against $E^{-3}$. In the remaining term set $z=\log(1/E)$; $V\asymp1/E$ converts $V^{-2}E^{-3}\rd E$ into a bounded multiple of $|\rd z|$. For a site with size $D_j$ and mark $D_i^{-4}$ its exceptional range satisfies
\[
 z\le C+C'\min\{2^j,2^i,1+\log L,U\}.
\]
Indeed $V^{1/8}\le D_j^2,D_i^4$ gives the first two caps. If $D_j<4L$, the size cap is already $O(1+\log L)$; otherwise exceptionality forces $V<L^{16}$. Rounding supplies the last cap. Integrating the exceptional-site probability by Tonelli and using the bound $cw_jw_i$ on the jointly marked site mass yields
\[
 I_{B_W}(h)\le C\left[1+\sum_{j,i\ge1}w_jw_i\min\{2^j,2^i,H\}\right],\qquad H=\min(1+\log L,U).
\]
For $y\ge2$ the product-weight tail of $\min(2^j,2^i)$ is $1/\lceil\log_2 y\rceil$ for the weak inequality. The sum is its tail integral up to $H$; changing countably many endpoints has no effect. Split at $\sqrt H$ for large $H$: the first part costs $O(\sqrt H)$ and the second $O(H/\log H)$. Bounded $H$ costs $O(1)$. As $W\le L<2W$, this is $O(F(\min\{\log(1+W),U\}))$. The upper is in the regular ergodic class, proving both comparisons.
\end{proof}

\section{Interpretation, prior work and reproducibility}
Infinite length exposes all clean-square frequencies that fit across the strip, which raises the minimum response as the strip widens. Yet at every fixed width the hidden joint coefficient can prevent very large coherent clean regions without changing either axial observation law. No \emph{single} regular field works for arbitrarily large $W$: each finite set eventually fits inside a strip, and all finite marginal laws determine the field law. The diagonal test also precludes agreement of this particular pair on all crosses. We do not conclude that arbitrary joint cross measurements identify the susceptibility. Nor does the construction preserve all pair correlations. For directionally ergodic fields, unequal laws on a full strip in that direction are actually mutually singular: the frequency limit of a distinguishing cylinder event separates them. Planar ergodicity alone does not guarantee this for each axial shift.

\cat{Relation to earlier problems} Translation-invariant extension of specified marginal measures is a classical problem; see Goldstein et al.~\cite{extension}. Benjamini, Gurel-Gurevich and Peled~\cite{kwise} study the limitations of bounded-order independence, including percolation. Neither a bound on observation order nor a two-point statistic supplies every marginal along an infinite strip. Skolnick and Torquato~\cite{medium} compare different structures and transport properties at common two-point data. Our observation is stronger along the axes but weaker in other directions: it deliberately does not fix a remote diagonal pair. Geometric lower bounds for graph Laplacians from the distribution of constrained sites are studied by Lenz, Stollmann and Stolz~\cite{graph}; the elementary pinned-cell estimate above is sufficient here. Lenoble, Pastur and Zagrebnov~\cite{bose} relate low-energy spectral tails in random potentials to the perfect Bose gas. Our target is the derivative of its normal density, not the occupation of a condensate mode. The construction combines these issues for a specified binary reference, not for a general disorder distribution.

\cat{Scope of the checks}
In the separately archived Lean companion, \texttt{adjacent\_band\_mask} verifies the two-output identity in Section~3 for any neighboring index, either high-bit bias and any additive test weight on the pair. \texttt{planar\_child\_ratio} checks the aligned affine zero count in Lemma~\ref{refclean}; the finite origin and edit factors are checked separately. Other finite lemmas in that companion concern sums of counts and observation statistics. They do not establish the infinite strip extension, spectral bounds, price, or Bose conclusions; these have the analytic proofs above. Exact finite enumerations test both band directions and the diagonal, and exhibit a three-site band with total variation $1/2$ if the parity constraint is put on the masking digit instead. In the $D=4$, $L=1$ pre-edit fixture, at $v=2,h=1/2$, the finite Neumann normalized trace of $(H+h)^{-2}$ averages to $0.148546124288$ for the reference versus $0.146672480263$ for the alternative (rounded). A finite edited Neumann box has a zero mode with positive probability. Its unrounded inverse-moment mean is not the inverse moment of the infinite-volume DOS.

\cat{What a cross would reveal in a known host} In a pre-edit host of known origin, the joint word on the row and column through $(0,0)$ recovers $d$ at the origin and all slope bits by comparing it with the sites at distances $1,2,4,\ldots,D/2$ on each arm. It therefore identifies the entire affine word and can detect the gated seed distribution. This is a conditional experiment; unrestricted pictures of a hidden random host do not supply its location and pre-edit word. In particular it gives no general reconstruction claim for cross measurements in stationary media.

The experiment concerns exact distributions or a specified population tolerance, not inference from one observed specimen. The model has positive fixed hopping and trap strength, independent conditional refreshes and no particle interactions. No uniform gap, universality class, localization behavior or condensation type follows.

\end{document}